\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\Tr}{\operatorname{Tr}}

\title[Five circulant weighing matrix keys]{Nonexistence of five circulant weighing matrices
of orders $390$, $858$, $558$, $310$ and $620$}
\author{Machine-written note; see the provenance statement}
\date{31 December 2026, version 1.4}

\begin{document}

\begin{abstract}
We prove nonexistence of circulant weighing matrices of orders $390$ and $858$ with weight
$144$, order $558$ with weight $196$, and orders $310$ and $620$ with weight $225$.
All five keys were open in Gordon's table at the specified snapshot. We specialize Tan's
generalized multiplier theorem to a cyclotomic fold, exclude its nonzero shifts by
integer energy bounds, and rule out the resulting symmetric folds using self-conjugacy,
prime valuations and exhaustive finite searches. The ancillary programs use exact arithmetic
and include replayable searches and controls.
\end{abstract}

\maketitle

\section{The theorem and method}\label{sec:intro}

We use Gordon's notation~\cite{GordonCWM}: $\mathrm{CW}(n,s)$ is a circulant weighing matrix of
order $n$ and weight $s^2$, that is, a row $X\in\{0,\pm1\}^{n}$ on the cyclic group $C_n$ with
$XX^{(-1)}=s^2$ in $\Z[C_n]$. The statement covers proper and improper matrices alike: nothing
below uses more than this equation and $|X|\le1$.

\begin{theorem}\label{thm:main}
There is no $\mathrm{CW}(858,12)$, no $\mathrm{CW}(558,14)$, no $\mathrm{CW}(310,15)$, no
$\mathrm{CW}(620,15)$ and no $\mathrm{CW}(390,12)$.
\end{theorem}

All five keys are listed as Open, with no comment, in Gordon's \texttt{cwm.json} at commit
\texttt{d4a0c5a}~\cite{GordonCWM}. The five cases resist the ordinary coprime multiplier method on the full cyclic group:
each order shares a prime with the square root of its weight, and that root has multiple
prime divisors. Passing to a quotient can restore coprimality but loses information about
individual coefficients, so restricting the quotient to a finite list need not exclude its lifts.

Our common method retains one weight prime $p$ and a complementary cyclic factor $C_m$.
Taking a nontrivial character on $C_p$ produces a row over cyclotomic integers on $C_m$.
Tan's generalized multiplier theorem~\cite{Tan2018} makes the multiplier act up to a shift
and a root of unity (Lemma~\ref{lem:T}); a residue-class energy bound eliminates all
nonzero shifts for these five keys. The symmetric fold has substantially fewer orbit
values. We then apply classical self-conjugacy, further quotient arguments, and finite
integer searches. Sections~\ref{sec:858} and~\ref{sec:310} give the remaining hand
obstructions, Section~\ref{sec:558} treats the weight-$196$ case, and
Section~\ref{sec:390} classifies $48$ symmetric rows on $C_{195}$ and excludes their lifts.
Applying a nonprincipal character of a contraction kernel and then the generalized
multiplier theorem is not new here: Tan~\cite{Tan2026} (August 2026) and
Gordon~\cite{Gordon2026Character} (19 December 2026) did this before us, for other keys.
Related work and provenance are collected in Section~\ref{sec:credit}.

\section{Setting}\label{sec:setting}

Let $X$ be a $\mathrm{CW}(n,s)$. For $d\mid n$ the \emph{fold} of $X$ to $C_d$ is
$X_d(z)=\sum_{x\equiv z \bmod d}X(x)$. It satisfies $X_dX_d^{(-1)}=s^2$ (its character values are
character values of $X$), its entries are at most $n/d$ in absolute value, and its sum is
$\pm s$. For a row $R$ on $C_m$ write $\mu(R)=\sum_y yR(y)\bmod m$ for the first moment; $R$ is
\emph{centred} if $\mu(R)=0$. For $s\ge1$ let $H_m(s)$ be the group of units modulo $m$ that are
powers of every prime of $s$ modulo $m$. For a group $H$ of units, ``$R$ is fixed by $H$'' means
$R(hy)=R(y)$ for all $h\in H$.

\begin{lemma}[centring]\label{lem:centring}
Let $R$ be an integer row on $C_m$ with $RR^{(-1)}=s^2$, $\sum R=s$ and $\gcd(m,s)=1$. Then $R$ has
exactly one centred translate, and that translate is fixed by $H_m(s)$.
\end{lemma}

\begin{proof}
Translating $R$ by $c$ changes $\mu$ by $-cs$, and $s$ is a unit modulo $m$, so exactly one
translate is centred. For $t\in H_m(s)$, Theorem~4.1 of~\cite{AGZ2019} (an integer row with entries
bounded by $d$ is their $\mathrm{ICW}_d(m,s^2)$) says that $t$ is a multiplier: $R^{(t)}=\pm gR$
for some $g\in C_m$. (The proof of Lemma~\ref{lem:T} below, with $\Z[w]$ replaced by $\Z$ and $W$ by
$R$, proves this too.) The
sign is $+$ because both sides have sum $s\neq0$. Comparing first moments, $t\mu(R)=\mu(R)+gs$, so
$g=0$ when $R$ is centred. Hence $R(t^{-1}y)=R(y)$ for all $y$.
\end{proof}

\begin{lemma}[zero shift]\label{lem:Z}
Let $W$ be a row on $C_m$ with values in a ring of algebraic integers, all of whose character
values are nonzero. If $W(y)=\zeta W(y-c)$ for all $y$, with $\zeta$ a root of unity, then $c=0$
and $\zeta=1$.
\end{lemma}

\begin{proof}
For every character $\psi$, $\psi(W)=\zeta\psi(c)\psi(W)$, so $\zeta\psi(c)=1$. The trivial
character gives $\zeta=1$, and then $\psi(c)=1$ for all $\psi$, so $c=0$.
\end{proof}

\section{Lemma T and the reduction to the symmetric case}\label{sec:T}

Fix a prime $p\mid s$ and $m>1$ with $pm\mid n$ and $\gcd(m,s)=1$ (so $p\nmid m$), and put
$b=n/(pm)$. Identify $C_{pm}=C_p\times C_m$, $x\mapsto(x\bmod p,x\bmod m)$. Let $Z$ be an integer
row on $C_{pm}$ with $ZZ^{(-1)}=s^2$ (for us, the fold of $X$, with $|Z|\le b$), write
$Z_e(y)=Z(e,y)$, and put $w=\zeta_p$,
\[
F=\sum_e Z_e\ \text{(the fold to $C_m$)},\qquad W=\sum_e w^eZ_e\in\Z[w][C_m].
\]
A character $(\chi,\psi)$ of $C_p\times C_m$ with $\chi(e)=w^{je}$, $j\ne0$, takes on $Z$ a Galois
conjugate of $\psi(W)$, so $\psi(W)\cj{\psi(W)}=s^2$ for every character $\psi$ of $C_m$, and the
same holds for every Galois conjugate. Since $w\equiv1$ modulo $\lambda=1-w$ and
$\Z[w]/\lambda=\F_p$, we have $W\equiv F\pmod\lambda$.

Let $U=U(p,m,s)$ be the set of units $u$ modulo $pm$ with $u\equiv1\pmod p$, $u\bmod m$ a power of
$p$ modulo $m$, and $u$ a power of $r$ modulo $pm$ for every prime $r\neq p$ of $s$. It is a group.

\begin{lemma}[Lemma T, specialization of Tan's generalized multiplier theorem]\label{lem:T}
Theorem~3.4 of~\cite{Tan2018}, which generalizes Theorem~3.3 of~\cite{ArasuMa2012}, gives the following specialization. For every $u\in U$ there are a root of unity $\varepsilon\in\Z[w]$ (so $\varepsilon=\pm w^j$, and
$\varepsilon=\pm1$ if $p=2$) and $g\in C_m$ with $W(uy)=\varepsilon W(y-g)$ for all $y\in C_m$.
\end{lemma}

\begin{proof}
Let $K=\Q(\zeta_{pm})$ and let $\sigma\in\mathrm{Gal}(K/\Q)\cong(\Z/pm)^*$ correspond to $u$. Then
$\sigma$ fixes $w$, because $u\equiv1\pmod p$. We show that $\sigma$ fixes every prime ideal of
$K$ above every prime of $s$. For a prime $r\ne p$ of $s$, $r\nmid pm$, so $r$ is unramified in $K$
with decomposition group $\langle r\bmod pm\rangle$, which contains $u$. For $p$, write
$K=\Q(w)\Q(\zeta_m)$: $p$ is totally ramified in $\Q(w)$ and unramified in $\Q(\zeta_m)$ with
Frobenius $\zeta_m\mapsto\zeta_m^p$, so its decomposition group is $(\Z/p)^*\times\langle p\bmod
m\rangle$, which contains $(1,u\bmod m)$. Now fix $\psi$ and put $\beta=\psi(W)\in K$. Since
$\beta\cj\beta=s^2$, every prime ideal $P$ with $v_P(\beta)>0$ lies above a prime of $s$, so
$v_P(\sigma\beta)=v_{\sigma^{-1}P}(\beta)=v_P(\beta)$ for all $P$, and $\sigma(\beta)/\beta$ is a
unit.

Let $W^{(u)}=\sum_yW(y)\,y^{u}$ (so $W^{(u)}(uy)=W(y)$) and $W^*=\sum_y\cj{W(y)}\,y^{-1}$, and put
$E=W^{(u)}W^*/s^2\in\Q(w)[C_m]$. Then $\psi(W^{(u)})=\sigma(\psi(W))$ and
$\psi(W^*)=\cj{\psi(W)}=s^2/\psi(W)$, so $\psi(E)=\sigma(\beta)/\beta$ is a unit. For every
$\tau\in\mathrm{Gal}(K/\Q)$ (an abelian group, so $\tau$ commutes with complex conjugation),
$|\tau\sigma\beta|^2=\tau\sigma(\beta\cj\beta)=s^2=|\tau\beta|^2$, so every conjugate of $\psi(E)$
has absolute value $1$, and $\psi(E)$ is a root of unity by Kronecker's theorem. By Fourier
inversion the coefficients of $E$ lie in $\frac1m\Z[\zeta_{pm}]$; by construction they lie in
$\frac1{s^2}\Z[w]$. Since $\gcd(m,s^2)=1$ they are algebraic integers of $\Q(w)$, so they lie in
$\Z[w]$. Next, $\psi(EE^*)=|\psi(E)|^2=1$ for all $\psi$, so $EE^*=1$, and at the identity
$\sum_y|E(y)|^2=1$. The same holds for $E^\tau$ for every $\tau\in\mathrm{Gal}(\Q(w)/\Q)$; summing
over the $p-1$ such $\tau$ gives $\sum_y\Tr_{\Q(w)/\Q}(E(y)\cj{E(y)})=p-1$. For $0\ne\gamma\in\Z[w]$
the arithmetic and geometric mean inequality gives
$\Tr(\gamma\cj\gamma)\ge(p-1)N(\gamma\cj\gamma)^{1/(p-1)}\ge p-1$. So exactly one coefficient
$E(g')$ is nonzero, with equality throughout: all conjugates of $|E(g')|^2$ equal $1$, and $E(g')$
is a root of unity $\varepsilon'$ of $\Q(w)$. Thus $W^{(u)}W^*=s^2\varepsilon'g'$. Multiplying by
$W$ and using $W^*W=s^2$ gives $W^{(u)}=\varepsilon'g'W$, that is $W(y)=\varepsilon'W(uy-g')$ for
all $y$. Applying this to $u^{-1}\in U$ and substituting $y\mapsto uy$ gives the statement.
\end{proof}

For $p=2$ the row $W$ is $Z_0-Z_1$. The proof uses only $ZZ^{(-1)}=s^2$, integrality and
$\gcd(m,s)=1$; no bound on the entries of $Z$ is needed. We use this in Section~\ref{sec:858}.

\begin{proposition}[consequences]\label{prop:cons}
Let $X$ be a $\mathrm{CW}(n,s)$, $Z$ its fold to $C_{pm}$, and $u\in U$ with $u\not\equiv1\pmod
m$, of order $k$ modulo $m$, with $N_u=1+u+\dots+u^{k-1}$ and $V=\langle u\rangle$ modulo $pm$.
Replace $X$ by $\pm$ a translate so that $\sum F=s$ and $F$ is centred (Lemma~\ref{lem:centring}).
Let $(\varepsilon,g)$ be as in Lemma~\ref{lem:T}.
\begin{enumerate}
\item $N_ug=0$ and $\varepsilon^k=1$. If $p$ is odd and $k$ is odd, $\varepsilon=w^j$.
\item Let $P=F\bmod p$ and $\mathrm{sig}=\varepsilon\bmod\lambda=\pm1$. Then $P(y-g)=\mathrm{sig}\,P(y)$.
\item Suppose $g\ne0$, of order $t$, and $\mathrm{sig}=1$ (or $p$ odd and $\mathrm{sig}=-1$ with $t$ even: then
  replace $t$ by $t/2$ below; with $p$ odd, $\mathrm{sig}=-1$ and $t$ odd, $P=0$ at once). Put $t'=t$ and
  $d=m/t'$. Then the fold $F_d$ of $F$ to $C_d$ is centred, has norm $s^2$, sum $s$, entries at
  most $\min(s,n/d)$, so it lies in the complete list $L_d$ of such rows fixed by $H_d(s)$, and
  $F_d\equiv t'P\pmod p$ on $C_d$. If every row $R\in L_d$ with $R\not\equiv0\pmod p$ fails the
  energy bound below, then $P=0$.
\item If $P=0$ then $\tilde F=F/p$ is an integer row with $|\tilde F|\le b$, sum $s/p$, norm
  $(s/p)^2$, centred, hence fixed by $H_m(s/p)$. If the complete list $\tilde K$ of such rows is
  empty, the case is impossible.
\item If $g=0$ then $\varepsilon=1$ and $Z$ is fixed by $V$.
\end{enumerate}
\emph{Energy bound.} For $R\in L_d$ and $z\in C_d$, the $t'$ entries of $F$ on the coset above $z$
are integers $\equiv t'^{-1}R(z)\pmod p$, of absolute value at most $B=\min(pb,s)$, with sum
$R(z)$. If the sum over $z$ of the least possible sum of their squares exceeds $s^2=\sum F^2$, no
$F$ has fold $R$.
\end{proposition}

\begin{proof}
(1) Iterating Lemma~\ref{lem:T} $k$ times gives
$W(y)=W(u^ky)=\varepsilon^kW(y-(1+u^{-1}+\dots+u^{-(k-1)})g)$, and
$1+u^{-1}+\dots+u^{-(k-1)}=u^{-(k-1)}N_u$. Lemma~\ref{lem:Z} applies ($|\psi(W)|=s$) and gives
$\varepsilon^k=1$ and $N_ug=0$. If $p$ and $k$ are odd, $(-w^j)^k=-w^{jk}\ne1$, since $-1$ is not
a power of $w$.

(2) $u\bmod m$ lies in $H_m(s)$: it is a power of $p$ modulo $m$ and a power of every other
prime of $s$ modulo $pm$, hence modulo $m$. So $F(uy)=F(y)$ by Lemma~\ref{lem:centring}. Reducing
$W(uy)=\varepsilon W(y-g)$ modulo $\lambda$ gives $P(y)=P(uy)=\mathrm{sig}\,P(y-g)$.

(3) By (2), if $\mathrm{sig}=1$, $P$ is constant on the cosets of $\langle g\rangle$; if $p$ is odd and
$\mathrm{sig}=-1$, then $P(y-tg)=(-1)^tP(y)$, which gives $P=-P$, so $P=0$ for $t$ odd ($p$ is
then odd), and $P$ constant on the cosets of $\langle 2g\rangle$ for $t$ even. The fold $F_d$ is
centred because $\mu(F_d)\equiv\mu(F)\pmod d$, its norm and sum are those of $F$, it sums $n/d$
entries of $X$, and $\sum F_d^2=s^2$; Lemma~\ref{lem:centring} puts it in $L_d$. On the coset
above $z$ all $t'$ values of $P$ are equal, so $F_d(z)\equiv t'P(z)$. The entries of $F$ are at
most $pb$ (the fold of $pb$ entries of $X$) and at most $s$. So $F_d$ is a row of $L_d$ that is
$\equiv0\pmod p$ or passes the energy bound; under the hypothesis it is $\equiv0$, and since $t'$
divides $m$ it is a unit modulo $p$, so $P=0$.

(4) $|F|\le pb$ gives $|\tilde F|\le b$; $\mu(\tilde F)=p^{-1}\mu(F)=0$; $\gcd(m,s/p)=1$ and
Lemma~\ref{lem:centring} apply.

(5) The trivial character gives $\sum_yW(uy)=\varepsilon\sum_yW(y)$, and $|\sum W|=s\ne0$, so
$\varepsilon=1$. Then $\sum_ew^e(Z_e(uy)-Z_e(y))=0$ for every $y$. The only $\Z$-linear relation
among $1,w,\dots,w^{p-1}$ is that their sum is zero, so $\delta=Z_e(uy)-Z_e(y)$ does not depend on
$e$; summing over $e$ gives $p\delta=F(uy)-F(y)=0$. As $u\equiv1\pmod p$, multiplication by $u$
on $C_{pm}$ is $(e,y)\mapsto(e,uy)$, so $Z(ux)=Z(x)$.
\end{proof}

\begin{proposition}[the cases $g\ne0$]\label{prop:step0}
At the levels of Table~\ref{tab:step0}, every case $g\ne0$ of Proposition~\ref{prop:cons} is
impossible. Hence, after the normalisation, the fold $Z$ of a $\mathrm{CW}(n,s)$ to $C_{pm}$ is
fixed by $V$ (the \emph{symmetric case}).
\end{proposition}

\begin{table}[ht]
\centering
\small
\begin{tabular}{lccccccccc}
\toprule
key & $(p,m)$ & $b$ & $u$ & $k$ & nonzero $g$ & $t$ & $d$ & $|L_d|$ (not $0\bmod p$; pass) & $|\tilde K|$\\
\midrule
$\mathrm{CW}(858,12)$ & $(3,143)$ & 2 & 157 & 5 & 10 & 11 & 13 & 9 (8; 0) & 0\\
$\mathrm{CW}(558,14)$ & $(2,279)$ & 1 & 109 & 5 & 30 & 31 & 9 & 9 (0; 0) & 0\\
$\mathrm{CW}(310,15)$ & $(5,62)$ & 1 & 191 & 3 & 30 & 31 & 2 & 1 (0; 0) & 0\\
$\mathrm{CW}(620,15)$ & $(5,124)$ & 1 & 501 & 3 & 30 & 31 & 4 & 3 (2; 0) & 0\\
$\mathrm{CW}(390,12)$ & $(3,65)$ & 2 & 16 & 3 & 12 & 13 & 5 & 1 (0; 0) & 0\\
\bottomrule
\end{tabular}
\caption{The step for the cases $g\ne0$. In each case $u\in U$, every nonzero $g\in\ker N_u$ has
order $t$, and only $\mathrm{sig}=1$ occurs ($p=2$ or $k$ odd). The groups are
$V=\{1,157,196,235,313\}$, $\{1,109,163,343,469\}$, $\{1,191,211\}$, $\{1,501,521\}$, $\{1,16,61\}$.}
\label{tab:step0}
\end{table}

\begin{proof}
Every entry of the table is recomputed by \texttt{anc/cwlib.py} (\texttt{reduce\_key}) by exhaustive
enumeration of the orbit values of $L_d$ and $\tilde K$ and an exact dynamic program for the
energy bound. Two of the cases are short by hand. For $\mathrm{CW}(858,12)$, the rows of $L_{13}$
other than $12\delta_0$ are $4T$ with $T$ a ternary row of weight $9$; at a point $z$ with
$R(z)=4T(z)=\pm4$ the $11$ entries of $F$ above $z$ are $\equiv11^{-1}R(z)\equiv2R(z)\equiv\mp1
\pmod 3$, lie in $[-6,6]$ and sum to $\pm4$, so the least sum of their squares is
$5\cdot2^2+6\cdot1^2=26$ (five entries $\pm2$ and six $\mp1$), and the nine such points need
$234>144$. For $\tilde K$ of $\mathrm{CW}(858,12)$ (sum $4$, norm $16$, entries at
most $2$, fixed by $H_{143}(4)=\langle2\rangle$, whose orbits on $C_{143}$ have sizes $1,10,12,60,60$),
the only way to write $16$ as $\sum|O|v_O^2$ is $4\cdot1+1\cdot12$, with sum $\pm2\pm12\ne4$.
\end{proof}

\begin{remark}[a correction to the lane text]\label{rem:corr1}
The table of the lane file that first stated Proposition~\ref{prop:step0} (CWREST8, Part~2) gives
``$0$ rows not $0\bmod p$'' for every list. That is not so for $\mathrm{CW}(858,12)$ at $C_{13}$
($8$ of the $9$ rows are not $0\bmod3$) or for $\mathrm{CW}(620,15)$ at $C_4$ ($2$ of the $3$ rows
are not $0\bmod5$). Those rows are excluded by the energy bound of
Proposition~\ref{prop:cons}, as Table~\ref{tab:step0} says; lane CWSYM3 states this correctly for
$\mathrm{CW}(858,12)$. The conclusion is unchanged.
\end{remark}

\section{\texorpdfstring{A mod $q$ self-conjugacy lemma}{A mod q self-conjugacy lemma}}\label{sec:M}

\begin{lemma}[Lemma M]\label{lem:M}
Let $R$ be an integer row on $C_d$ with $RR^{(-1)}=s^2$, $q$ a prime with $q\mid s$ and
$q\nmid d$, $k=v_q(s)$, and suppose that $-1$ is a power of $q$ modulo $d$ (or $d\le2$). Then every
entry of $R$ is divisible by $q^k$.
\end{lemma}

\begin{proof}
Let $\rho$ be a character of $C_d$ of order $f\mid d$. Then $-1$ is a power of $q$ modulo $f$ too.
In $\Q(\zeta_f)$ the prime $q$ is unramified with decomposition group $\langle q\bmod f\rangle$,
which contains $-1$, that is, complex conjugation. So conjugation fixes every prime $P$ above
$q$, and $v_P(\rho(R))=v_P(\cj{\rho(R)})$. The two add up to $v_P(s^2)=2k$, so $v_P(\rho(R))=k$
for every $P\mid q$, and $q^k$ divides $\rho(R)$ in $\Z[\zeta_f]$ (for $f=1$, $\rho(R)=\pm s$).
Fourier inversion gives $dR(x)=\sum_\rho\rho(R)\cj{\rho(x)}\in q^k\Z[\zeta_d]\cap\Z=q^k\Z$, and
$q\nmid d$ gives $q^k\mid R(x)$.
\end{proof}

This is the classical self-conjugacy argument of Turyn~\cite{Turyn1965}, followed by Fourier
inversion. It is also a special case of the group-ring divisibility result attributed to
Lander in Theorem~2.2 of~\cite{AGZ2019}.

\section{\texorpdfstring{$\mathrm{CW}(858,12)$}{CW(858,12)}}\label{sec:858}

Level $(p,m)=(3,143)$, $b=2$, $V=\langle157\rangle$ modulo $429$. Write
$C_{429}=C_3\times C_{11}\times C_{13}$, a point $(e,y,a)$. Then $157\equiv1\pmod3$,
$157\equiv3\pmod{11}$ and $157\equiv1\pmod{13}$, so $V$ acts on $C_{11}$ as $\langle3\rangle$
(orbits $\{0\}$, the squares $Q$ and the nonsquares $N$, of sizes $1,5,5$) and trivially on
$C_3\times C_{13}$. By Proposition~\ref{prop:step0}, a $\mathrm{CW}(858,12)$ gives, after
normalisation, an integer row $Z$ on $C_{429}$ with $|Z|\le2$, $ZZ^{(-1)}=144$, $\sum Z=12$, $Z$
fixed by $V$, and $F=\sum_eZ_e$ (on $C_{143}$) centred, hence fixed by $H_{143}(12)$, which acts
as $\langle3\rangle$ on both $C_{11}$ and $C_{13}$. The classes of $\langle3\rangle$ on $C_{13}$
are $\{0\}$ and four classes of size $3$.

\emph{Step 1 (the folds to $C_{143}$ and $C_{33}$).} There are exactly $8$ rows $F$ with these
properties and $|F|\le6$. In each of them $F(y,a)=0$ for $y\ne0$ and $F(0,a)=4T(a)$, where $T$ is a
ternary row on $C_{13}$ fixed by $\langle3\rangle$ with $T(0)=0$, $T=\pm1$ on three of the four
classes of size $3$ and $T=0$ on the fourth. The fold $G$ of $Z$ to $C_{33}=C_3\times C_{11}$ is
fixed by $V$, has norm $144$, entries at most $26$ and fold $12\delta_0$ to $C_{11}$; there are
exactly $6$ such rows and all vanish off $y=0$: $G(e,Q)=G(e,N)=0$ for every $e$. (Both lists:
\texttt{anc/k858.py}, from the complete lists of the folds to $C_{11}$ ($3$ rows) and $C_{13}$
($9$ rows) and the $8$ remaining orbit values, each list checked at every lag.)

\emph{Step 2 (a multiplier of the fold to $C_{39}$).} Let $Y$ be the fold of $Z$ to
$C_{39}=C_3\times C_{13}$; it is an integer row with $YY^{(-1)}=144$ and fold $F_{13}=4T$ to
$C_{13}$. Lemma~\ref{lem:T} applies to $Y$ with $p=3$, $m=13$, $s=12$, and $u=16\in U(3,13,12)$:
$16\equiv1\pmod 3$, $16\equiv3\pmod{13}$ and $16=2^4$. With $W=\sum_ew^eY_e$ on $C_{13}$ it gives
$W(3a)=\varepsilon W(a-g)$. Modulo $\lambda$, $W\equiv4T\equiv T$, and $T(3a)=T(a)$, so
$T(a)\equiv\pm T(a-g)\pmod 3$, hence $T(a)=\pm T(a-g)$ since $T$ is ternary. If $g\ne0$ then
$T(a-2g)=T(a)$ and $2g$ generates $C_{13}$, so $T$ is constant, $T=T(0)=0$, which is false. So
$g=0$, and as in Proposition~\ref{prop:cons}(5) (with $F_{13}$ fixed by $\langle3\rangle$),
\emph{$Y$ is fixed by $a\mapsto3a$}.

\emph{Step 3 (mod $5$).} Every $V$-orbit on $C_{11}\setminus\{0\}$ has size $5$, so
$Y(e,a)=A(e,a)+5S(e,a)$ with $A(e,a)=Z(e,0,a)$ and $S(e,a)=Z(e,Q,a)+Z(e,N,a)$ (values on the
orbits). As $|A|\le2$, $A$ is the residue of $Y$ in $[-2,2]$. Column sums:
$\sum_eA(e,a)=F(0,a)=4T(a)$ and $\sum_eS(e,a)=0$ (as $F$ vanishes off $y=0$). Row sums:
$\sum_aS(e,a)=G(e,Q)+G(e,N)=0$.

\emph{Step 4 (no $Y$; by hand).} Put $\alpha_a=\sum_ew^eA(e,a)$, $\sigma_a=\sum_ew^eS(e,a)$ and
$y_a=\alpha_a+5\sigma_a$, so $y=W$. At the characters of $C_{39}$ that are nontrivial on $C_3$,
Parseval on $C_{13}$ gives $\sum_a|y_a|^2=144$.
\begin{itemize}
\item Since $\sum_eS(e,a)=0$, $\sigma_a=\sum_e(w^e-1)S(e,a)\in\lambda\Z[w]$. So $\sigma_a=0$ or
  $|\sigma_a|^2\ge3$; and $\sigma_a=0$ forces $S(\cdot,a)$ constant, hence $0$. The norms in
  $\lambda\Z[w]$ are $3$ times norms of $\Z[w]$, so $|\sigma_a|^2\in\{3\}\cup[9,\infty)$.
\item Where $T(a)=\pm1$, $A(\cdot,a)$ is a triple in $[-2,2]$ with sum $\pm4$, a permutation of
  $\pm(2,1,1)$ or $\pm(2,2,0)$, so $\alpha_a$ is $\pm w^j$ or $\mp2w^j$, $|\alpha_a|^2\in\{1,4\}$.
  Where $T(a)=0$, $A(\cdot,a)$ has sum $0$ and $|\alpha_a|^2\in\{0,3,9,12\}$.
\item If $\sigma=0$ everywhere, $\sum_a|y_a|^2\le9\cdot4+4\cdot12=84<144$. So $\sigma\ne0$
  somewhere.
\item By Step 2, $\alpha$ and $\sigma$ are constant on the classes of $\langle3\rangle$. On a class
  with $T=\pm1$ and $\sigma\ne0$, $|\alpha+5\sigma|^2\ge49$ at each of its $3$ points (for
  $|\sigma|^2\ge9$, $|\alpha+5\sigma|\ge15-2=13$; for $|\sigma|^2=3$, $\sigma$ is one of six
  values and the twelve $\alpha$ give the minimum $49$), and $3\cdot49=147>144$. So $\sigma$
  vanishes on the three classes with $T\ne0$.
\item Then $\sum_a\sigma_a=\sigma_0+3\sigma_z=0$ by the row sums, with $z$ the class with $T=0$.
  Since $\sigma\ne0$ somewhere, $\sigma_z\ne0$, so $|\sigma_0|^2=9|\sigma_z|^2\ge27$, and
  $|y_0|\ge5\sqrt{27}-\sqrt{12}=13\sqrt3$, so $|y_0|^2\ge507>144$. Contradiction.
\end{itemize}
This proves Theorem~\ref{thm:main} for $\mathrm{CW}(858,12)$. It rests on
Proposition~\ref{prop:step0}, the two short lists of Step~1, and Lemma~\ref{lem:T} once more in
Step~2.

\emph{Second route, by search.} \texttt{anc/k858.py} also lists every row $Y$ on $C_{39}$ fixed by
$a\mapsto3a$ with fold $4T$, $|Y|\le22$ and $YY^{(-1)}=144$, for each of the $8$ rows $T$: there are
$72$ in all, and none passes the column test of Step~3 (so none passes the row test either). An
independent program of the project's third check (FABLE-PUB30) reported the same $72$ and $0$.

\section{\texorpdfstring{$\mathrm{CW}(558,14)$}{CW(558,14)}}\label{sec:558}

Level $(p,m)=(2,279)$, $b=1$, so $Z=X$; $V=\langle109\rangle$ modulo $558$, and modulo $279$,
$V=\{1,64,109,163,190\}=H_{279}(14)$. Write $C_{558}=C_2\times C_9\times C_{31}$, a point
$(e,a,y)$; $V$ acts on $C_{31}$ as $\langle2\rangle$ (orbits $\{0\}$ and six of size $5$) and
trivially on $C_2\times C_9$. In the symmetric case $X$ is fixed by $V$, $F=X_0+X_1$ on
$C_{279}$ is centred with sum $14$, and $D=X_0-X_1$ has norm $196$ and sum $\pm14$. Let $D'$ be the
centred translate after choosing a sign, $D(y)=\sigma D'(y+c)$ with $\sum D'=14$ and
$\sigma=\pm1$. Both $D$ and $D'$ are fixed by $V$ (the latter by
Lemma~\ref{lem:centring}), so $D'(y+c)=D'(y+v^{-1}c)$ for $v\in V$, and Lemma~\ref{lem:Z} gives
$(1-v^{-1})c=0$: $c\equiv0\pmod{31}$, while $c\bmod9$ is free.

\emph{Step 1 ($C_{62}$).} The folds $F_{31}$, $D_{31}$ are fixed by $\langle2\rangle$, so they lie in
$\pm L_{31}$, the $9$ rows on $C_{31}$ fixed by $\langle2\rangle$ with sum $14$ and norm $196$ (such
rows are automatically centred). The fold of $X$ to $C_{62}$ is
$(G_0,G_1)=((F_{31}+D_{31})/2,(F_{31}-D_{31})/2)$ with $|G|\le9$ and $\sum|G|\le196$: $16$ pairs pass,
with $(G_0(0),G_1(0))\in\{(-1,0),(0,-1),(4,0),(0,4)\}$.

\emph{Step 2 ($C_{18}$ and the fixed point of $C_{31}$).} The fold $Y$ of $X$ to $C_{18}$ is
$Y(e,a)=X(e,a,0)+5\sum_iX(e,a,O_i)$, so $X(e,a,0)$ is the residue of $Y(e,a)$ in $\{-1,0,1\}$
modulo $5$, and $Y\equiv\pm2\pmod5$ is impossible; also $\sum_aX(e,a,0)=G_e(0)$. The fold $F_9$ is
centred, so it lies in $L_9$ ($9$ rows, fixed by $H_9(14)=\{1,4,7\}$); $D_9$ is $\pm$ a translate of
a row of $L_9$, and all $9$ translates are tried. Of all combinations, $4$ survive, all with
$F_9=14\delta_0$, $D_9=\pm14\delta_0$ (translate $0$), and $X(e,a,0)=-1$ at one point
$(e,0)$ and $0$ elsewhere. So the two classes with $G_e(0)=4$ are impossible, and every shift
$c\not\equiv0\pmod 9$ is excluded here.

\emph{Step 3 ($C_{93}$).} For each survivor the fold $F'$ of $F$ to $C_{93}=C_3\times C_{31}$ is a
$3\times6$ matrix of free nonzero-orbit values in $[-6,6]$, together with the fixed $y=0$ column $(\sum_{a\equiv b}F(a,0))_b$, row sums
from $F_9$, column sums the orbit values of $F_{31}$, energy $(196-1)/5=39$ and norm $196$ at every
lag of $C_{93}$: exactly one in each case. The four survivors give two distinct inputs
$(F_9,F',F(\cdot,0))$.

\emph{Step 4 (no $F$; by search).} For each input, \texttt{anc/k558.py} lists every row $F$ on
$C_{279}=C_9\times C_{31}$ with $|F|\le2$ (two points of $C_{558}$ lie above each point), fixed
by $\langle2\rangle$, with the fixed column, the fold $F'$ to $C_{93}$, the fold $F_9$ and
$FF^{(-1)}=196$. Group the points by $a\bmod3$: each group is listed by a meet in the middle over
the orbits, the lags that are $0\bmod3$ in $C_9$ stay inside a group, so the three intra-group
autocorrelations must add up to $196\delta$ on $C_3\times C_{31}$; the join is by a linear hash
modulo $2^{61}-1$ with an exact check of each hit, and every joined row is tested at every lag
of $C_{279}$. Options per group: $4987$, $8131$, $8131$; triples with the intra-group lags right:
$41{,}532$; rows with $FF^{(-1)}=196$: \textbf{none}, for both inputs. Every $X$ in the symmetric
case has such an $F$, so the symmetric case is empty, and with Proposition~\ref{prop:step0}
Theorem~\ref{thm:main} holds for $\mathrm{CW}(558,14)$.

\begin{remark}[pruning and soundness]
Before the join, an option of a group is dropped if $|\chi(U_b)|^2>196$ at a character $\chi$ of
$C_3\times C_{31}$, where $U_b$ is the part of $F$ in the group; this is sound because the three
terms are nonnegative and add up to $196$. The replay uses rigorous rational intervals.
With $H=10^8$, approximate the sine and cosine of every required root of unity by integers
divided by $H$, with error at most $2/H$. A rational approximation to $\pi$ is obtained from
Machin's arctangent identity and alternating-series remainder bounds. Evaluate the cosine
Taylor polynomial through degree $30$ at the rational angle reduced to $[-\pi,\pi]$;
the remainder is bounded by $4^{32}/32!$. The combined angular and polynomial error is less
than $1/H$, and flooring introduces less than another $1/H$. Sine is obtained by a quarter-turn.
An option has at most $93$ entries of magnitude at most $2$, so the scaled real and imaginary
sums $A,B$ each have error at most $372$. Drop it only if
\[
  \max(0,|A|-372)^2+\max(0,|B|-372)^2>196H^2.
\]
The implementation uses the same cosine intervals to give an upper bound on the
target character value, including for the nonconstant targets of planted controls. All comparisons are integer comparisons. A genuine option therefore
cannot be dropped. The linear hash can only add false hits, which the exact check removes. The counts $4987$, $8131$, $8131$ and
$41{,}532$ equal those of lane CWSYM2's program, which shares no code with ours. A planted control
(a random sparse row with its own folds and autocorrelation in place of $196\delta$) is found in
each of $6$ trials (\texttt{k558.py plant 6}).
\end{remark}

\begin{remark}[a correction to the lane text]\label{rem:corr2}
The lane text of Step~2 (CWSYM, Part~1, Step~2) says that $F_9$ and $D_9$ are centred. That holds
for $F_9$, and for $D_9$ only when $c\equiv0\pmod9$. For $c\not\equiv0$, $D_9$ is a translate of a
centred row. The lane programs, the critic and our program try every translate, so the case split
is complete as run; the wording above states it so.
\end{remark}

\section{\texorpdfstring{$\mathrm{CW}(310,15)$ and $\mathrm{CW}(620,15)$}{CW(310,15) and CW(620,15)}}\label{sec:310}

\emph{$\mathrm{CW}(310,15)$.} Level $(5,62)$, $b=1$, so $Z=X$; $V=\{1,191,211\}$, and
$191\equiv211\equiv1\pmod{10}$, $191\equiv5$ and $211\equiv25\pmod{31}$. Write
$C_{310}=C_5\times C_2\times C_{31}$, a point $(e,f,y)$; $V$ acts trivially on $C_{10}$ and as
$\langle5\rangle$ on $C_{31}$, whose orbits off $0$ have size $3$. By Proposition~\ref{prop:step0},
$X$ is fixed by $V$ after normalisation.
\begin{itemize}
\item The fold $Q$ of $X$ to $C_{10}$ has $QQ^{(-1)}=225$, and $-1\equiv3^2$ modulo $10$, so
  Lemma~\ref{lem:M} with $q=3$ gives $Q\equiv0\pmod3$. Also
  $Q(e,f)=X(e,f,0)+3\sum_jX(e,f,O_j)$, so $X(e,f,0)\equiv0\pmod 3$, hence $X(e,f,0)=0$.
\item The fold $F$ of $X$ to $C_{62}$ has norm $225$; $3$ is a primitive root modulo $31$ and
  $3^{15}\equiv-1\pmod{62}$, so Lemma~\ref{lem:M} gives $F\equiv0\pmod 3$. With $|F|\le5$,
  $F\in\{0,\pm3\}$, and $\sum F^2=225$ gives exactly $25$ nonzero points.
\item $F(f,0)=\sum_eX(e,f,0)=0$, so the support of $F$ lies off $y=0$, and it is a union of
  $V$-orbits of size $3$. But $3\nmid25$.
\end{itemize}

\emph{$\mathrm{CW}(620,15)$.} Level $(5,124)$, $b=1$, $V=\{1,501,521\}$, trivial on $C_{20}$ and
$\langle5\rangle$ on $C_{31}$; a point $(e,f,y)\in C_5\times C_4\times C_{31}$. Let $W$ be the fold of
$X$ to $C_{310}$: $|W|\le2$, norm $225$, fixed by $V$. Its fold to $C_{10}$ (that of $X$) is
$\equiv0\pmod3$ by Lemma~\ref{lem:M}, and equals $A+3S$ with $A=W(\cdot,\cdot,0)\in[-2,2]$, so $A=0$.
Its fold $G$ to $C_{62}$ is $\equiv0\pmod 3$ by Lemma~\ref{lem:M}; write $G=3G'$, so $\sum G'^2=25$.
$G'(f,0)=\sum_eA(e,f)/3=0$ and $G'$ is fixed by $V$, so $\sum G'^2\equiv0\pmod3$, against $25$.

\texttt{anc/k310\_620.py} checks the finite facts used here. With Proposition~\ref{prop:step0} this
proves Theorem~\ref{thm:main} for these two keys.

\section{\texorpdfstring{$\mathrm{CW}(390,12)$}{CW(390,12)}}\label{sec:390}

Level $(p,m)=(3,65)$, $b=2$, $V=\{1,16,61\}$ modulo $195$. Write
$C_{195}=C_3\times C_5\times C_{13}$, a point $(e,c,a)$, and $C_{65}=C_5\times C_{13}$, a point
$(c,a)$. Since $16\equiv1\pmod{15}$ and $16\equiv3\pmod{13}$, $V$ acts on $C_{13}$ as
$\langle3\rangle$ (classes $\{0\}$ and four of size $3$) and trivially on $C_3\times C_5$. Let
$\mathcal S$ be the set of integer rows $Z$ on $C_{195}$ with $|Z|\le2$, $ZZ^{(-1)}=144$,
$\sum Z=12$, fixed by $V$, and with $F=\sum_eZ_e$ on $C_{65}$ centred. By
Proposition~\ref{prop:step0} a $\mathrm{CW}(390,12)$ gives, after normalisation, a row of
$\mathcal S$. We list $\mathcal S$ (it has $48$ rows) and then show that no row of $\mathcal S$ is
the fold of a $\mathrm{CW}(390,12)$.

\subsection{The fold to \texorpdfstring{$C_{65}$}{C65}}

\begin{lemma}\label{lem:F390}
Let $D$ be an integer row on $C_{65}$ with $|D|\le6$ and $DD^{(-1)}=144$. Then there are a sign
$\sigma$, a point $(c_h,h)\in C_{65}$ and a ternary row $T$ on $C_{13}$, fixed by
$\langle3\rangle$, with $T(0)=0$, $\sum T=3$ and $TT^{(-1)}=9$, such that
$D(c,a)=4\sigma T(a-h)$ for $c=c_h$ and $D(c,a)=0$ for $c\ne c_h$. If $D$ is centred with sum $12$,
then $\sigma=1$ and $(c_h,h)=(0,0)$. There are exactly $8$ such rows $T$, and none has a nonzero
period.
\end{lemma}

\begin{proof}
As $2^6=64\equiv-1\pmod{65}$, Lemma~\ref{lem:M} with $q=2$, $k=2$ gives $D=4D'$ with $D'$
an integer row, $|D'|\le1$, $D'D'^{(-1)}=9$, so $\sum D'=3\sigma$ with $\sigma=\pm1$. By
Lemma~\ref{lem:centring} exactly one translate $T_1(y)=\sigma D'(y+y_0)$ is centred, and it is
fixed by $H_{65}(3)=\langle3\rangle$. The orbits of $\langle3\rangle$ on $C_{65}$ have sizes $1$,
$4$, $3$ (four times) and $12$ (four times), and the support of $T_1$, of size $9$, is a union of
orbits. The only way to write $9$ as a sum of sizes of distinct orbits is $3+3+3$, and the orbits
of size $3$ lie in the subgroup $c=0$. So $T_1(c,a)=T(a)$ for $c=0$ and $0$ otherwise, with $T$ as
stated, and $D(y)=4\sigma T_1(y-y_0)$. If $D$ is centred with sum $12$, then $\sigma=1$ and $D'$ is
itself the centred translate, so $y_0=0$. The last sentence is a check of the $81$ sign patterns
on the four classes.
\end{proof}

For $Z\in\mathcal S$ the lemma gives $F=4T'$ with $T'(c,a)=T(a)$ for $c=0$ and $0$ otherwise. We
number the $8$ rows $T$ from $0$ to $7$ as \texttt{anc/k390.py} lists them. Put
\[
W(c,a)=\sum_ew^eZ(e,c,a)\in\Z[w],\qquad S(c)=\sum_aW(c,a),\qquad w=\zeta_3,\quad\lambda=1-w .
\]
Then $WW^*=144$ on $C_{65}$ and $W\equiv F\pmod\lambda$, as in Section~\ref{sec:T}.

\begin{remark}[the cases $g\ne0$ by hand]
For this key Table~\ref{tab:step0} has a short substitute, found by the critic lane
GPT-CRIT-R56-ROLL-NEW. By Lemma~\ref{lem:F390} $F=4T'$, and $4T'\equiv T'\pmod3$ with $T'$ ternary of
weight $9$. If $g\ne0$, then $g$ has order $13$ and Proposition~\ref{prop:cons}(2) (with
$\mathrm{sig}=1$) makes $T'$ constant on the cosets of a group of order $13$. But $13\nmid9$.
\end{remark}

\subsection{A ramified form of Lemma M}

\begin{lemma}[Lemma M$'$]\label{lem:Mr}
Let $R$ be an integer row on $C_d$ with $RR^{(-1)}=s^2$, fixed by a group $V$ of units modulo $d$.
Let $q$ be a prime with $q\mid s$ and $q\mid d$, $k=v_q(s)$, and write $d=q^ad'$ with $q\nmid d'$.
For $f=q^bf'\mid d$ with $b\ge1$ and $q\nmid f'$, let $D_q(f)$ be the group of units $u$ modulo $f$
with $u\bmod f'$ a power of $q$ modulo $f'$. Suppose that for every such $f$ the element $-1$
lies in the subgroup of $(\Z/f)^*$ generated by $V\bmod f$ and $D_q(f)$. Then for every nontrivial
character $\chi$ of $C_{q^a}$ and every $c'\in C_{d'}$,
\[
\sum_{e\in C_{q^a}}\chi(e)R(e,c')\in q^k\Z[\zeta_{q^a}],\qquad C_d=C_{q^a}\times C_{d'} .
\]
For $a=1$ this says that every column $(R(e,c'))_{e\in C_q}$ is constant modulo $q^k$.
\end{lemma}

\begin{proof}
Let $\rho=\chi\times\psi$ be a character of $C_d$ with $\chi$ nontrivial; its order $f$ is divisible
by $q$. The value $\beta=\rho(R)\in\Q(\zeta_f)$ is fixed by the image of $V$ in
$\mathrm{Gal}(\Q(\zeta_f)/\Q)=(\Z/f)^*$, so it lies in the fixed field $E$ of that image. In
$\Q(\zeta_f)=\Q(\zeta_{q^b})\Q(\zeta_{f'})$ the prime $q$ is totally ramified in the first factor
and unramified in the second with Frobenius $\zeta_{f'}\mapsto\zeta_{f'}^q$, so its decomposition
group is $D_q(f)$. The Galois group is abelian, so every prime of $E$ above $q$ has as decomposition
group the image of $D_q(f)$ in $(\Z/f)^*/(V\bmod f)$, which by hypothesis contains the image
of $-1$, that is, complex conjugation. So conjugation fixes every prime $P$ of $E$ above $q$, and
$v_P(\beta)=v_P(\cj\beta)$. The two add up to $v_P(s^2)=2v_P(q^k)$, so $v_P(\beta)=v_P(q^k)$ for
every $P\mid q$, and $\beta/q^k$ is an algebraic integer.

Fix $\chi$ and put $r(c')=\sum_e\chi(e)R(e,c')\in\Z[\zeta_{q^a}]$. For every character $\psi$ of
$C_{d'}$, $\psi(r)=(\chi\times\psi)(R)$ is divisible by $q^k$, so by Fourier inversion
$d'r(c')=\sum_\psi\psi(r)\cj{\psi(c')}$ is divisible by $q^k$, and so is $r(c')$, since
$\gcd(d',q)=1$. For $a=1$ and $\chi(1)=\zeta_q$,
$r(c')=\sum_{e<q-1}(R(e,c')-R(q-1,c'))\zeta_q^e$ in the basis $1,\zeta_q,\dots,\zeta_q^{q-2}$ of
$\Z[\zeta_q]$, which gives the last statement.
\end{proof}

\begin{corollary}\label{cor:S}
For $Z\in\mathcal S$, $S\equiv0\pmod3$ in $\Z[w]$, and $S''=S/3$ is a row on $C_5$ with
$S''S''^*=16$. There are $150$ rows on $C_5$ with values in $\Z[w]$ and this norm.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:Mr} to the fold $G$ of $Z$ to $C_{15}=C_3\times C_5$ with $q=3$, $k=1$ and the
trivial group in place of $V$. For $f=3$, $D_3(3)=(\Z/3)^*$. For $f=15$, $3$ is a primitive root
modulo $5$, so $D_3(15)=(\Z/15)^*$. Both contain $-1$. As $S(c)=\sum_ew^eG(e,c)$, $S\equiv0\pmod 3$.
The count is an exhaustive list.
\end{proof}

\subsection{Valuations above \texorpdfstring{$3$}{3}, and the rows of type A}

Let $K_0$ be the fixed field of $\langle3\rangle$ in $\Q(\zeta_{13})$, $M=K_0(\zeta_5)$ and $L=M(w)$.
Then $L$ is the fixed field of $V$ in $\Q(\zeta_{195})$. As $3$ has order $3$ modulo $13$, it splits
in $K_0$ into four primes $P$ with residue field $\F_3$, and complex conjugation fixes none of
them, because $-1$ is not a power of $3$ modulo $13$. As $3$ has order $4$ modulo $5$, each $P$ is
inert in $M$: there is one prime $\mathfrak p$ of $M$ above $P$, with residue field $\F_{81}$. As
$3$ ramifies in $\Q(w)$ and not in $M$, there is one prime $\mathfrak P$ of $L$ above $\mathfrak p$,
with ramification index $2$. So $v_{\mathfrak P}(\lambda)=1$, $v_{\mathfrak P}(9)=4$ and
$v_{\mathfrak P}(x)=2v_{\mathfrak p}(x)$ for $x\in M$.

For a row $T$ of Lemma~\ref{lem:F390} and a character $\psi\ne1$ of $C_{13}$, $\psi(T)\in K_0$
and $\psi(T)\cj{\psi(T)}=9$, so $v_P(\psi(T))+v_{\cj P}(\psi(T))=2$ for each $P$. Call $T$ \emph{of
type A} if this pair is always $(2,0)$ or $(0,2)$, and \emph{of type B} if $(1,1)$ occurs. With
$\zeta_{13}\mapsto\beta\in\F_{27}$ and $s_t=\sum_aT(a)\beta^{ta}$, $T$ is of type A exactly when no
$t\not\equiv0$ has $s_t=s_{-t}=0$. The computation gives type A for the rows $1,2,5,6$ and type B
for $0,3,4,7$.

For a character $\mu=(\varphi,\psi)$ of $C_{65}=C_5\times C_{13}$ we have $\mu(W)\in L$,
$\mu(W)\cj{\mu(W)}=144$ and $\mu(F)=4\psi(T)$, so
\begin{equation}\label{eq:cong}
\mu(W)\equiv4\psi(T)\pmod{\mathfrak P},\qquad
v_{\mathfrak P}(\mu(W))+v_{\cj{\mathfrak P}}(\mu(W))=v_{\mathfrak P}(144)=4 .
\end{equation}
If $\psi\ne1$ and the valuations of $\psi(T)$ at $(P,\cj P)$ are $(2,0)$, then \eqref{eq:cong} at
$\cj{\mathfrak P}$ gives $v_{\cj{\mathfrak P}}(\mu(W))=0$, and hence
\begin{equation}\label{eq:good}
v_{\mathfrak P}(\mu(W))=4=2v_P(\psi(T))\qquad\text{for every $\varphi$.}
\end{equation}

\begin{lemma}[Lemma F]\label{lem:Fact}
Let $Z\in\mathcal S$ with $T$ of type A. Then $Q=W\,T'^{(-1)}/9$ (convolution on $C_{65}$) has values
in $\Z[w]$, is fixed by $V$, and satisfies $QQ^*=16$ and $W=QT'$.
\end{lemma}

\begin{proof}
We show that $\mu(W)\mu(T'^{(-1)})=\mu(W)\cj{\psi(T)}$ is divisible by $9$ for every
$\mu=(\varphi,\psi)$. If $\psi=1$, then $\mu(W)=\varphi(S)$ is divisible by $3$
(Corollary~\ref{cor:S}) and $\psi(T)=3$. If $\psi\ne1$, then type A and \eqref{eq:good}, used at
$\mathfrak P$ or at $\cj{\mathfrak P}$, give $v_{\mathfrak P}(\mu(W))=2v_P(\psi(T))$ for every
$\mathfrak P\mid3$, so $v_{\mathfrak P}(\mu(W)\cj{\psi(T)})=v_{\mathfrak P}(\psi(T)\cj{\psi(T)})=
v_{\mathfrak P}(9)$; away from $3$, $9$ is a unit. By Fourier inversion, $65\,W\,T'^{(-1)}$ is
divisible by $9$, and $\gcd(65,9)=1$. So $Q$ has values in $\Z[w]$. It is fixed by $V$ because $W$
and $T'$ are. Its character values have absolute value $12\cdot3/9=4$, so $QQ^*=16$, and
$QT'=W\,T'^{(-1)}T'/9=W$, since $T'T'^{(-1)}=9$.
\end{proof}

So for $T$ of type A the row $Z$ is determined by $T$ and $Q$: the sums $\sum_eZ_e=4T'$ and
$\sum_ew^eZ_e=QT'$ determine every column $(Z(e,c,a))_e$.

\begin{proposition}\label{prop:typeA}
There are exactly $210$ rows $Q$ on $C_{65}$ with values in $\Z[w]$, fixed by $V$, with $QQ^*=16$.
Among the pairs $(T,Q)$, exactly $48$ give integral rows $Z$ with $|Z|\le2$, $6$ for each of the $8$
rows $T$, and all $48$ lie in $\mathcal S$. In particular $\mathcal S$ has exactly $24$ rows with
$T$ of type A.
\end{proposition}

\begin{proof}
By computation (\texttt{anc/k390.py}). The list of $Q$ is exhaustive: $Q$ is a $5\times5$ array of
Eisenstein integers $Q(c,j)$, $j$ a class of $C_{13}$, with $\sum_{c,j}|O_j||Q(c,j)|^2=16$; its fold
to $C_5$ is one of the $150$ rows of Corollary~\ref{cor:S}, its fold to $C_{13}$ is one of $18$ rows,
and each row $c$ is drawn from all five-tuples of weighted energy at most $16$ with the right sum
($91{,}357$ in all). There are $1{,}386{,}210$ arrays of total energy $16$ before the
$C_{13}$ fold check, and $1170$ after requiring that fold to be one of the $18$ rows.
All survivors are tested at every lag. Each of
the $48$ rows $Z$ is tested against the definition of $\mathcal S$ at every lag. For type A,
Lemma~\ref{lem:Fact} says that no row is missed.
\end{proof}

\subsection{The rows of type B}

Let $T$ be of type B and fix a character $\psi\ne1$ of $C_{13}$. In each of the four rows of type B
the valuations of $\psi(T)$ are $(2,0)$ at one pair of conjugate primes of $K_0$ and $(1,1)$ at the
other. Let $P_g$ be the prime with valuation $2$ (the \emph{good} prime) and $\{P_h,P_{h'}\}$ the pair
with valuations $(1,1)$ (the \emph{bad} pair).

\begin{lemma}[Lemma B]\label{lem:B}
Let $Z\in\mathcal S$ with $T$ of type B, write $Z_e(c,a)=Z(e,c,a)$ and put $\Delta=Z_1-Z_2$.
\begin{enumerate}
\item $\sum_a\Delta(c,a)\equiv0\pmod3$ for every $c\in C_5$.
\item $\psi(\Delta(c,\cdot))\in P_g^2$ for every $c\in C_5$.
\item $\psi(Z_2(c,\cdot))\in P_g$ for every $c\in C_5$.
\item For $P_h$ or for $P_{h'}$ (call it $P_h$) there is $r\in\F_3$ with
  $\psi(\Delta(c,\cdot))\equiv r\pmod{P_h}$ for every $c\in C_5$.
\item If $v_{\mathfrak P}(\mu(W))=2$ for $\mu=(1,\psi)$ at the two primes above the bad pair, then
  $r=0$ in \textup{(4)}.
\end{enumerate}
\end{lemma}

\begin{proof}
From $w=1-\lambda$ and $w^2=-1-w=-2+\lambda$ we get
$W=Z_0+wZ_1+w^2Z_2=(F-3Z_2)-\lambda\Delta$. For a character $\mu=(\varphi,\psi')$ of $C_{65}$ put
$A=\mu(F-3Z_2)$ and $B=-\mu(\Delta)$. Both lie in the ring of integers of $M$, and
$\mu(W)=A+\lambda B$. For nonzero terms $v_{\mathfrak P}(A)$ is even and $v_{\mathfrak P}(\lambda B)$ is odd;
with the convention $v(0)=+\infty$, the terms cannot cancel at the lower finite valuation, so
\begin{equation}\label{eq:min}
v_{\mathfrak P}(\mu(W))=\min\bigl(2v_{\mathfrak p}(A),\,1+2v_{\mathfrak p}(B)\bigr).
\end{equation}
We use the following inversion. Let $x_c$, $c\in C_5$, be integers of $K_0$ and $i\ge1$. If
$\sum_c\varphi(c)x_c\in\mathfrak p^i$ for all five characters $\varphi$ of $C_5$, then
$5x_c\in\mathfrak p^i$, so $x_c\in\mathfrak p^i\cap K_0=P^i$, because $5$ is prime to $3$ and
$\mathfrak p$ is unramified over $P$.

(1) Take $\psi'=1$. By Corollary~\ref{cor:S}, $\mu(W)=\varphi(S)$ is divisible by $3$, so
$v_{\mathfrak P}(\mu(W))\ge2$, and \eqref{eq:min} gives $v_{\mathfrak p}(B)\ge1$ for every
$\varphi$. The inversion with $x_c=\sum_a\Delta(c,a)$ gives (1).

(2), (3) Take $\psi'=\psi$ and the primes above $P_g$. By \eqref{eq:good},
$v_{\mathfrak P}(\mu(W))=4$ for every $\varphi$. In \eqref{eq:min} the first term is even and the
second odd, so $v_{\mathfrak p}(A)=2$ and $v_{\mathfrak p}(B)\ge2$. The second fact and the inversion
give (2). As $F$ lives on $c=0$, $\mu(F)=4\psi(T)$ has $v_{\mathfrak p}=2$, so
$v_{\mathfrak p}(3\mu(Z_2))=v_{\mathfrak p}(\mu(F)-A)\ge2$ and $v_{\mathfrak p}(\mu(Z_2))\ge1$ for
every $\varphi$. The inversion gives (3).

(4) Take $\psi'=\psi$ and the two primes of $L$ above the bad pair. By \eqref{eq:cong} both valuations of
$\mu(W)$ are at least $1$ and they add up to $4$. The automorphisms $\zeta_5\mapsto\zeta_5^j$ of $L$
over $K_0(w)$ fix every $\mathfrak P$, since $\mathfrak P$ is the only prime of $L$ above $P$, and
they permute the values $\mu(W)$ with $\varphi\ne1$. So these four values have the same pair of
valuations, one of $(1,3)$, $(2,2)$, $(3,1)$, and at one of the two primes, say above $P_h$, the
valuation is at least $2$. By \eqref{eq:min}, $v_{\mathfrak p}(B)\ge1$ there: with
$x_c=\psi(\Delta(c,\cdot))$, $\sum_c\varphi(c)x_c\in\mathfrak p$ for the four characters
$\varphi\ne1$. Over $\F_{81}$ the $4\times5$ matrix $(\varphi(c))_{\varphi\ne1,c}$ has rank $4$ and
kills the constant vectors, so the residues of the $x_c$, which lie in $\F_3$, are all equal.

(5) Under the hypothesis the valuation above $P_h$ is at least $2$ for $\varphi=1$ too, and the
inversion applies with all five characters.
\end{proof}

\begin{proposition}\label{prop:S2}
$\mathcal S$ has exactly $48$ rows, those of Proposition~\ref{prop:typeA}.
\end{proposition}

\begin{proof}
Let $T$ be of type B. The units of $C_{13}$ map $\mathcal S$ to itself and carry row $0$ to the rows
$3$, $4$, $7$ (computed), so let $T$ be row $0$. Every $Z\in\mathcal S$ with this $T$ satisfies the
following.
\begin{enumerate}
\item Its fold $G$ to $C_{15}$ satisfies $\sum_ew^eG(e,c)=3S''(c)$ with $S''$ one of the $150$ rows of
  Corollary~\ref{cor:S}, and $\sum_eG(e,c)$ is $12$ for $c=0$ and $0$ otherwise. This determines $G$
  from $S''$.
\item Its fold $Y$ to $C_{39}=C_3\times C_{13}$ is fixed by $V$, with $|Y|\le10$, $YY^{(-1)}=144$ and fold
  $4T$ to $C_{13}$. There are exactly $9$ such rows, and for each of them the hypothesis of
  Lemma~\ref{lem:B}(5) holds (computed exactly in $\Z[\zeta_{195}]$; the value at $\mu=(1,\psi)$
  depends on $Y$ only). The folds of $G$ and $Y$ to $C_3$ agree.
\item Each slice $Z(\cdot,c,\cdot)$ is fixed by $V$, has entries in $[-2,2]$, column sums $4T(a)$ for
  $c=0$ and $0$ otherwise, and row sums $G(e,c)$. It satisfies Lemma~\ref{lem:B}(1) and~(3), (2)
  modulo $P_g$ (a deliberately weaker necessary condition than modulo $P_g^2$), and (4) with
$r=0$, for $P_h$ or for $P_{h'}$.
\item The five slices add up to $Y$, and their autocorrelations on $C_{39}$ add up to $144\delta$ (this
  is $ZZ^{(-1)}=144$ at the lags $(d_3,0,d_{13})$).
\end{enumerate}
The maps $e\mapsto e+1$, $e\mapsto-e$ and $c\mapsto2c$ keep $T$ and map $\mathcal S$ to itself; under
them the $150$ rows $S''$ form $12$ orbits. For one $S''$ of each orbit and for both choices of the bad
prime, \texttt{anc/k390b.py} lists the slices allowed by (3) and joins them by a meet in the middle on
(4). The entries of the sum and all $39$ lags are packed linearly into one exact integer with base $2048$, so a true
row always matches. Entry-sum discrepancies have magnitude at most $20$; each lag of a
single block has magnitude at most $156$, so the sum-of-lags discrepancy has magnitude
at most $924$. Both are less than the base, hence equal packings force equality of
every coordinate by successive reductions modulo the base. The replay stores the
two-slice side, streams the three-slice side, and keeps every matching index pair;
every match is tested at every lag of $C_{195}$. One row is found. Its closure
under the three maps and the units of $C_{13}$ has $24$ rows with $T$ of type B, and they are the $24$
rows of Proposition~\ref{prop:typeA} with $T$ of type B.
\end{proof}

\subsection{No row lifts}

Let $X$ be a $\mathrm{CW}(390,12)$, normalised as above. Write $C_{390}=C_2\times C_{195}$, let
$X_0,X_1$ be the restrictions of $X$ to the two cosets of $C_{195}$, and put $Z=X_0+X_1$ and
$Z^-=X_0-X_1$. Then $Z\in\mathcal S$. The character values of $Z^-$ are those of $X$ at the characters
that are nontrivial on $C_2$, so $Z^-$ is an integer row on $C_{195}$ with
$Z^-Z^{-(-1)}=144$, and $|Z^-|\le2$.

\begin{proposition}\label{prop:lift}
There are $\sigma=\pm1$ and $t=(0,c_h,h)\in C_{195}$ such that the row $x\mapsto\sigma Z^-(x+t)$ lies
in $\mathcal S$.
\end{proposition}

\begin{proof}
Let $D=\sum_eZ^-_e$, the fold of $Z^-$ to $C_{65}$. It is an integer row with $DD^{(-1)}=144$ and
$|D|\le6$, so Lemma~\ref{lem:F390} gives $\sigma$, $T$ and $(c_h,h)$ with $D(c,a)=4\sigma T(a-h)$
for $c=c_h$ and $0$ otherwise.

Lemma~\ref{lem:T} applies to $Z^-$ at $(p,m)=(3,65)$ with $u=16\in U(3,65,12)$ ($16\equiv1\pmod3$,
$16\equiv3^4\pmod{65}$, $16=2^4$): with $W^-=\sum_ew^eZ^-_e$ there are $\varepsilon$ and
$g\in C_{65}$ with $W^-(16y)=\varepsilon W^-(y-g)$. As in Proposition~\ref{prop:cons}(1), whose proof uses
only this relation, $\varepsilon=w^j$ and $N_{16}\,g=0$. Here $N_{16}=1+16+61\equiv13\pmod{65}$, so
$g=(0,g_{13})$.

\emph{The shift.} Modulo $\lambda$ we have $W^-\equiv D$ and $\varepsilon\equiv1$, so
$D(16y)\equiv D(y-g)\pmod3$. Both sides are $\equiv\sigma T$ at the respective points, with $T$
ternary, so $T(3a-h)=T(a-h-g_{13})$ for all $a$. As $3\cdot9\equiv1\pmod{13}$ and $T(3b)=T(b)$,
$T(3a-h)=T(3(a-9h))=T(a-9h)$. So $T(b)=T(b+8h-g_{13})$ for all $b$, and since $T$ has no nonzero
period, $g_{13}=8h$.

\emph{The translate.} Let $t'=(c_h,h)$ and $W_t(y)=W^-(y+t')$. Then
\[
W_t(16y)=W^-(16(y+16^{-1}t'))=\varepsilon W^-(y+16^{-1}t'-g)=\varepsilon W_t(y+16^{-1}t'-t'-g),
\]
and $16^{-1}t'-t'-g=(c_h-c_h,\,9h-h-8h)=0$. So $W_t(16y)=\varepsilon W_t(y)$. Summing over $y$ and
using $|\sum W_t|=12$ gives $\varepsilon=1$.

\emph{The symmetry.} Let $Z_t(x)=Z^-(x+t)$. As in the proof of Proposition~\ref{prop:cons}(5),
$\delta(y)=Z_t(e,16y)-Z_t(e,y)$ does not depend on $e$, and $3\delta(y)=D_t(16y)-D_t(y)$ with
$D_t(y)=D(y+t')$. This is $0$, because $D_t(c,a)$ is $4\sigma T(a)$ for $c=0$ and $0$ otherwise. So
$Z_t$ is fixed by $V$. The row $\sigma Z_t$ has $|\sigma Z_t|\le2$ and norm $144$, and its fold to $C_{65}$ is
$4T'$, which has sum $12$ and is centred ($T$ is fixed by $\langle3\rangle$, so its first moment is
$0$ modulo $13$). So $\sigma Z_t\in\mathcal S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $\mathrm{CW}(390,12)$]
By Proposition~\ref{prop:lift}, $Z^-(x)=R(x-t)$ with $R\in\mathcal S\cup-\mathcal S$ and $t$ one of the
$65$ translations that are $0$ modulo $3$, and $X_0=(Z+Z^-)/2$ and $X_1=(Z-Z^-)/2$ are ternary. So at
every point $(Z,Z^-)$ is one of $(0,0)$, $(\pm1,\pm1)$, $(\pm2,0)$, $(0,\pm2)$. By
Proposition~\ref{prop:S2} there are $48\cdot96\cdot65=299{,}520$ triples $(Z,R,t)$ to test, and
\texttt{anc/k390.py} finds that \textbf{none} passes. With Proposition~\ref{prop:step0} this proves
the theorem for $\mathrm{CW}(390,12)$, and completes its proof for the five keys.
\end{proof}

\begin{remark}[other computations of the same lists]\label{rem:second390}
The $48$ rows are stored in \texttt{anc/s2\_390.json} with their SHA-256 digest. They were first listed
by lane CWSYM5 (two NumPy searches of several hours), and the critic lane GPT-CRIT-R56-ROLL-NEW
found the same $48$ rows by a search of its own in C++, with no lift in $898{,}560$ trials (all
$195$ translations). Neither program is part of this note. The folder \texttt{anc/second/} has two optional
programs that need NumPy. \texttt{k390\_np.py}, written apart from \texttt{k390.py}, gives the same
types, $210$ rows $Q$, $48$ rows and lift count. \texttt{kb2.py}, written from the text of the lemmas before its author
lane read \texttt{k390b.py}, searches all four rows of type B and all $150$ rows $S''$ with no symmetry
reduction. It uses Lemma~\ref{lem:B}(2) modulo $P_g^2$, (3), and (4) with all three values of $r$, and
does not use the list of rows $Y$ or part~(5). It finds exactly the $24$ rows of type B, all with
$r=0$. \texttt{anc/steps45.py} (standard library) checks the finite facts in the proofs of
Lemma~\ref{lem:F390} and Proposition~\ref{prop:lift} and counts the lift once more in plain loops,
again $0$ of $299{,}520$.
\end{remark}

\section{Certificates and controls}\label{sec:anc}

The folder \texttt{anc/} holds programs in the Python standard library only, except for the optional
subfolder \texttt{anc/second/}. \texttt{python3
anc/check.py --check} replays every list and search (runtime depends on the machine; use \texttt{--jobs 1} for a serial replay) and compares every count
and every SHA-256 digest of a canonical list with \texttt{anc/expected.json}; it also checks the
facts that each step needs (for example that the last list of Section~\ref{sec:558} is empty and that no row lifts in
Section~\ref{sec:390}).
\texttt{--negative} shows that a changed expectation is refused.
\begin{itemize}
\item \texttt{cwlib.py}: orbits, exhaustive lists, the energy dynamic program and
  Proposition~\ref{prop:step0} for the five keys (Table~\ref{tab:step0}).
\item \texttt{k858.py}, \texttt{k558.py}, \texttt{k310\_620.py}: Sections~\ref{sec:858},
  \ref{sec:558} and~\ref{sec:310}.
\item \texttt{k390.py}, \texttt{k390b.py}, \texttt{steps45.py}, with the stored list
  \texttt{s2\_390.json}: Section~\ref{sec:390}.
\item \texttt{controls390.py}: Lemma~\ref{lem:Mr} on the stored matrices described in the next item, for
  $a=1$ and $d\le1000$, with $V$ the exact stabiliser of the fold. The hypothesis holds in $810$ tests ($66$ of them only
  because of $V$), with $0$ failures of the conclusion; where it does not hold ($962$ tests) the
  conclusion fails in $661$.
\item \texttt{controls.py} on \texttt{gordon-cw-rows.json}: the $383$ stored matrices of $320$ keys
  with $n\le1000$ and $s\ge3$ that Gordon's table lists as existing (status Yes or All), from
  \texttt{cwm.json} at \texttt{d4a0c5a} (CC BY 4.0). Lemma~\ref{lem:T} and
  Lemma~\ref{lem:centring}: at $999$ levels, $2451$ tests of a multiplier $u$ (exactly one pair
  $(\varepsilon,g)$, $N_ug=0$, and $Z$ fixed by $u$ when $g=0$; $1547$ with $g=0$) and $8999$ tests
  of the centring lemma, $0$ problems. Lemma~\ref{lem:M}: $1135$ tests, $0$ failures; where $-1$ is
  not a power of $q$ modulo $d$ ($2045$ cases) the fold is not $0\bmod q$ in $1101$, so the
  hypothesis matters. Proposition~\ref{prop:step0} on existing keys: it closes for
  $\mathrm{CW}(62,4)$, $\mathrm{CW}(146,8)$, $\mathrm{CW}(254,8)$, $\mathrm{CW}(363,9)$ and
  $\mathrm{CW}(609,14)$ at some level, and every stored row of those keys is then fixed by $V$, as
  it must be; for $\mathrm{CW}(858,6)$ it closes at no level ($\tilde K$ is never empty).
\item \texttt{second/} (optional, needs NumPy, not run by \texttt{check.py}): \texttt{k390\_np.py} and
  \texttt{kb2.py}, described in Remark~\ref{rem:second390}, and \texttt{plant2.py}, which gives a planted
  row with its own folds and autocorrelation in place of $144\delta$ to \texttt{k390b.py} and to
  \texttt{kb2.py}; in $5$ trials (seeds $0$ to $4$) both find the planted row and no other.
\end{itemize}
No stored matrix of Gordon's table has the shape of the symmetric cases of
Sections~\ref{sec:858} and~\ref{sec:558} (weight $144$ at $n=858$ or $429$, or weight $196$ with
$V$ of order $5$ on $C_{31}$), so the last steps cannot be run on an existing matrix; the planted
control of Section~\ref{sec:558} stands in for that there. For Section~\ref{sec:390} the controls are
those of \texttt{controls390.py} and \texttt{plant2.py}, and the $48$ rows themselves, which satisfy
the conclusions of Proposition~\ref{prop:lift} under all $65$ translations and both signs ($6240$ cases,
\texttt{steps45.py}).

\section{Limits}\label{sec:limits}

\begin{itemize}
\item No human has read the proofs or the programs. All earlier checks and the version~1.2
  referee are machine checks. In version~1.2 the referee read Lemmas~\ref{lem:Mr},
  \ref{lem:Fact} and~\ref{lem:B} and made independent integer enumerations of the five keys.
  An additional C++ search in the review lane, omitting both Lemmas~\ref{lem:Fact}
  and~\ref{lem:B}, obtained the same $24$ type-B rows.
\item Exhaustive counts with digests are not a proof format checked by an independent proof
  assistant. Completeness depends on the written reductions, the code and the replay.
  The $558$ character prune can be switched off at the cost of a longer run.
\item The $858$ ancillary program has no planted control; the referee's independent
  programs recovered synthetic plants in the fold and quotient searches. Those are
  relaxed test targets, not weighing matrices.
\item The literature review is bounded. In particular the full theorem of Arasu and
  Ma~\cite{ArasuMa2012} was not inspected. The priority of the decisions is not asserted. The fixed-field and local valuation refinements
  may have antecedents not found in this search.
\item The status of the five keys is taken from Gordon's table at one commit; a later table may
  differ.
\end{itemize}

\section{Credit and related work}\label{sec:credit}

The v1.2 referee read the relevant portions of Turyn, McFarland, Arasu and Seberry,
Leung and Schmidt, Leung, Ma and Schmidt, Arasu, Gordon and Zhang, Tan's 2018 paper,
and Antakov. For Arasu and Ma only the abstract and Tan's citation were inspected.
For version~1.3 the full texts of Tan's 2026 paper and Gordon's December 2026 paper were
obtained; their introductions, preliminaries, statements of results and lists of keys were read,
and both texts were searched for the five orders. Gordon's pinned JSON table was inspected.
Record~3.0 is retained as the historical cross-reference, not an independent
priority check.

\begin{itemize}
\item Arasu, Gordon and Zhang (arXiv:1908.08447, first version 22 August 2019): Theorem~4.1, the
  multiplier theorem for folds, which they attribute to McFarland, is the input of
  Lemma~\ref{lem:centring}. Their Table~10 lists the open cases with $n\le200$ and weight at most
  $100$ of the table they treat; the five keys here are outside that range, and their status is
  taken from Gordon's table, which carries the open list forward.
\item Ming Ming Tan~\cite{Tan2018} (first arXiv version 6 October 2016), Theorem~3.4:
  the generalized multiplier theorem over cyclotomic coefficient rings already implies
  Lemma~\ref{lem:T}. It generalizes Arasu and Ma~\cite{ArasuMa2012}, Theorem~3.3, as Tan
  explicitly states. Our proof is included to show the specialization and conventions
  used here, not to claim the theorem.
\item McFarland~\cite{McFarland1970} and Arasu and Seberry~\cite{ArasuSeberry1996}: credited
  in~\cite{AGZ2019} for the multiplier theorems of weighing matrices.
\item Leung and Schmidt~\cite{LeungSchmidt2011}: finiteness of circulant weighing matrices of fixed
  weight, a related line of work on the same objects; Result~4.1 gives McFarland's
  multiplier result. Later multiplier work~\cite{LeungMaSchmidt2014} is also related.
\item Turyn~\cite{Turyn1965}: self-conjugacy, the idea of Lemma~\ref{lem:M} and Lemma~\ref{lem:Mr}.
  Arasu and Seberry's Theorems~3--5 also combine ramified self-conjugacy and
  column congruences. We did not locate the exact fixed-field form involving $V$
  in the material inspected. Lemmas~\ref{lem:Fact} and~\ref{lem:B} use local valuation
  and inversion arguments; their exact antecedents remain uncertain.
\item Tan~\cite{Tan2026} (first version 19 August 2026) applies nonprincipal characters of a $C_3$ or
  $C_4$ contraction kernel and the generalized multiplier theorem (her Result~2.4), and excludes
  eight keys, all of order at most $200$. None of the five keys here is among them.
\item Gordon~\cite{Gordon2026Character} (19 December 2026) develops this approach. His Theorem~3.3 is
  Tan's theorem in the form that contains Lemma~\ref{lem:T}, and his Lemma~3.2 describes the
  decomposition groups used in its proof; his Theorem~3.5 is a congruence on the subgroup fixed by a
  multiplier, which we do not use. For circulant weighing matrices he excludes, in this paper's
  notation, $\mathrm{CW}(112,6)$, $\mathrm{CW}(117,6)$, $\mathrm{CW}(195,6)$ and $\mathrm{CW}(156,9)$,
  and by the ordinary multiplier theorem $118$ further keys whose weight is the square of a prime
  power. The weights $144$, $196$ and $225$ are not of that kind, and his table lists the five
  keys as Open at commit \texttt{d4a0c5a} of 22 December 2026, after his paper.
\item Sowers~\cite{Sowers2026} (dated 26 December 2026, registered on Zenodo on 31 December 2026)
  independently applies the generalized multiplier theorem to cyclotomic images, together with an
  inertia group argument for a prime dividing both order and weight, and excludes $166$ keys, among
  them all open orders up to $203$. None of the five keys here is among them.
\item Antakov (hexagon:2612.00358v1, 3 December 2026): a residue-class energy-parity bound that
  decides neighbouring keys, among them $\mathrm{CW}(275,12)$, $\mathrm{CW}(451,12)$ and
  $\mathrm{CW}(451,14)$. Our energy bound in Proposition~\ref{prop:cons} is of a related kind. The
  five keys of Theorem~\ref{thm:main} do not occur in the text of his paper.
\item D.~M. Gordon's table~\cite{GordonCWM}: the open status of the keys and the stored matrices of
  the controls.
\end{itemize}

\subsection{Project history and provenance}

Each key is a row of record~3.0 of the project's corrections to
Gordon's tables~\cite{Record30}, on Zenodo with
\doi{10.5281/zenodo.25587883}. For each of the five
the record names as first public source \emph{none located}: its register of earlier work had no
earlier statement of the key. That is a lookup in a register, not a literature search, and it is
not evidence that no earlier statement exists. The record's rows are as follows; the finder and
critic lanes are machine lanes of the project, and ``agree'' means the critic recomputed the step
named.
\begin{itemize}
\item $\mathrm{CW}(858,12)$: found by lane CWSYM3 on the reduction of lane CWREST8; second check
  GPT-CRIT-CW858 (GPT, agree: ``Candidate No for proper and improper rows'').
\item $\mathrm{CW}(558,14)$: found by lane CWSYM2 with CWREST8 and CWSYM; second check
  GPT-CRIT-CW558 (GPT, agree: all $30$ nonzero shifts excluded, plants recovered).
\item $\mathrm{CW}(310,15)$ and $\mathrm{CW}(620,15)$: found by lane CWSYM4 with CWREST8; second
  check GPT-CRIT-R56-ROLL-NEW (GPT, agree, including improper rows).
\item $\mathrm{CW}(390,12)$: found by lane CWSYM5 with CWREST8; second check
  GPT-CRIT-R56-ROLL-NEW (GPT, agree, including improper matrices; its own search gives the same
  $48$ rows on $C_{195}$).
\end{itemize}
Version~1.0 of this note had the first four keys only. $\mathrm{CW}(390,12)$ was added in version~1.1 (Section~\ref{sec:390}), because its last search now replays in minutes.

\begin{itemize}
\item Within the project, lanes CWREST5, CWREST6 and CWREST7 (earlier forms of Lemma~T for $p=2$
  and $p=3$), CWREST8 (Lemma~T for every $p$ and Proposition~\ref{prop:step0}), CWSYM and CWSYM2
  ($\mathrm{CW}(558,14)$), CWSYM3 ($\mathrm{CW}(858,12)$, including the hand proof),
  CWSYM4 (Lemma~M, $\mathrm{CW}(310,15)$, $\mathrm{CW}(620,15)$), CWSYM5 ($\mathrm{CW}(390,12)$:
  first statement of Lemma~\ref{lem:Mr}, the reduction to $\mathcal S$, the first list of its $48$ rows
  and the lift), CW390-CERT (Lemma~\ref{lem:Fact}, Lemma~\ref{lem:B} with $r=0$ and the search in the
  standard library), CW390-CERT2 (the proofs in the lift, Lemma~\ref{lem:B}(2) and~(4) in the form
  given, and the second program for type B), and the GPT critic lanes named in
  this section.
\end{itemize}

\subsection{Use of AI}

A.~J. Johnson directed the project and chose this result for write-up. The five keys were found by
Claude Code lanes (Anthropic, Claude Opus~5.6 by their commit trailers) on 23 December 2026 and
checked by critic lanes of GPT (Codex, OpenAI; versions not recorded in the critic files), as
recorded in record~3.0~\cite{Record30}. Version~1.0 of this note and its programs were written by
one Claude Code lane (PAPER-CWKEYS; the session record names Claude Opus~5.5, the commit trailers
Claude Opus~5.6) on 24 December 2026 from the lane files, with its own code; a subagent of that lane
read the public pages of the works marked as read. The programs and proofs for
$\mathrm{CW}(390,12)$ were written by lanes CW390-CERT and CW390-CERT2, and version~1.1 of the note
by lane PAPER-CWKEYS2, all three on 24 December 2026 (Claude Code, Claude Opus~5.6 by their commit
trailers). Version~1.2 was prepared by the GPT-CWKEYS-CRIT referee (OpenAI GPT-6.2
Sol, high effort), with independent machine agents and exact enumerations before
opening the original ancillary programs. Versions~1.3 and~1.4, by a Claude Code session (Anthropic,
Claude Opus~5.6), change only the account of the papers of Tan~\cite{Tan2026},
Gordon~\cite{Gordon2026Character} and Sowers~\cite{Sowers2026}. AI systems produced this work.
No person has checked the mathematics, the programs, the data or the literature.
\emph{Human understanding: none.}

\bibliographystyle{plain}
\bibliography{refs}

@misc{AGZ2019,
  author       = {K. T. Arasu and Daniel M. Gordon and Yiran Zhang},
  title        = {New Nonexistence Results on Circulant Weighing Matrices},
  year         = {2019},
  howpublished = {arXiv:1908.08447 (v1 22 August 2019, v3 11 May 2021)},
  note         = {Read for this note: abstract page and the PDF of v3}
}

@phdthesis{McFarland1970,
  author = {R. L. McFarland},
  title  = {On Multipliers of Abelian Difference Sets},
  school = {The Ohio State University},
  year   = {1970},
  note   = {Selected relevant sections read for version 1.2}
}

@article{ArasuSeberry1996,
  author  = {K. T. Arasu and J. Seberry},
  title   = {Circulant weighing designs},
  journal = {J. Combin. Des.},
  volume  = {4},
  year    = {1996},
  pages   = {439--447},
  note    = {Selected relevant sections read for version 1.2}
}

@article{LeungSchmidt2011,
  author  = {K. H. Leung and B. Schmidt},
  title   = {Finiteness of circulant weighing matrices of fixed weight},
  journal = {J. Combin. Theory Ser. A},
  volume  = {118},
  year    = {2011},
  pages   = {908--919},
  note    = {Selected relevant sections read for version 1.2}
}

@article{Turyn1965,
  author  = {R. J. Turyn},
  title   = {Character sums and difference sets},
  journal = {Pacific J. Math.},
  volume  = {15},
  year    = {1965},
  pages   = {319--346},
  note    = {Lemma 3 and related discussion read for version 1.2}
}

@misc{GordonCWM,
  author       = {Daniel M. Gordon},
  title        = {Circulant weighing matrices (cwm.json), La Jolla Combinatorics Repository},
  year         = {2026},
  howpublished = {\url{https://github.com/dmgordo/circulant-weighing-matrices}, commit d4a0c5a, CC BY 4.0}
}

@misc{Record30,
  author       = {Addison J. Johnson},
  title        = {Candidate corrections to the {La Jolla} difference set, circulant weighing matrix and relative difference set tables (certificates and checkers), version 3.0},
  year         = {2026},
  howpublished = {Zenodo, \doi{10.5281/zenodo.25587883}, 24 December 2026}
}

@article{Tan2018,
  author = {Ming Ming Tan},
  title = {Group invariant weighing matrices},
  journal = {Des. Codes Cryptogr.},
  volume = {86},
  year = {2018},
  pages = {2677--2702},
  note = {\doi{10.1007/s10623-018-0466-5}; arXiv:1610.01914, first 6 October 2016. Section 3 read}
}

@article{ArasuMa2012,
  author = {K. T. Arasu and S. L. Ma},
  title = {Nonexistence of {CW}(110,100)},
  journal = {Des. Codes Cryptogr.},
  volume = {62},
  year = {2012},
  pages = {273--278},
  note = {\doi{10.1007/s10623-011-9516-y}. Abstract and Tan's attribution read}
}

@article{LeungMaSchmidt2014,
  author = {K. H. Leung and S. L. Ma and B. Schmidt},
  title = {A multiplier theorem},
  journal = {J. Combin. Theory Ser. A},
  year = {2014},
  note = {\doi{10.1016/j.jcta.2014.02.001}. Introduction and theorem statements read}
}

@misc{Tan2026,
  author = {Ming Ming Tan},
  title = {Character and Multiplier Obstructions for Circulant Weighing Matrices},
  year = {2026},
  howpublished = {arXiv:2608.18468},
  note = {First version 19 August 2026; read in part}
}

@misc{Gordon2026Character,
  author = {Daniel M. Gordon},
  title = {Character contractions for circulant weighing matrices and signed difference sets},
  year = {2026},
  howpublished = {arXiv:2612.32507},
  note = {Submitted 19 December 2026; read in part}
}

@misc{Sowers2026,
  author = {Caleb Sowers},
  title = {Character-Image Multipliers, Ramified Inertia Descent, and Circulant Weighing Matrices Through Order 200},
  year = {2026},
  howpublished = {Zenodo, \doi{10.5281/zenodo.25732938}},
  note = {Dated 26 December 2026, registered 31 December 2026; read in part, list of keys read in full}
}

\end{document}